\documentclass[12pt,a4paper,reqno]{amsart}
\usepackage[a4paper,top=2.6cm,bottom=2.6cm,left=3.35cm,right=3.35cm,heightrounded]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Nonabelian chief factors in two-leg reciprocity},
 pdfauthor={Lucas Duchet-Annez},pdfsubject={Finite group theory and arithmetic geometry. Research preprint}}
\makeatletter
\def\@settitle{\begin{center}\baselineskip14pt\bfseries
 \uppercasenonmath\@title\@title\end{center}}
\def\@setauthors{\begin{center}\vspace{14pt}\normalsize
 \MakeUppercase{Lucas Duchet-Annez}\end{center}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}
\newcommand{\et}{\mathrm{\acute et}}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Inn}{Inn}
\DeclareMathOperator{\Out}{Out}
\DeclareMathOperator{\Inndiag}{Inndiag}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\St}{St}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\SO}{SO}

\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\PSU}{PSU}
\DeclareMathOperator{\PSp}{PSp}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\PGU}{PGU}
\DeclareMathOperator{\PGSp}{PGSp}
\DeclareMathOperator{\PGO}{PGO}
\DeclareMathOperator{\PGammaL}{P\Gamma L}
\DeclareMathOperator{\PGammaO}{P\Gamma O}
\DeclareMathOperator{\Sz}{Sz}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\im}{im}
\title[Nonabelian chief factors]{Nonabelian chief factors in two-leg reciprocity}
\author{Lucas Duchet-Annez}
\address{ORCID \href{https://orcid.org/0009-0000-3038-308X}{0009-0000-3038-308X}}
\date{December 2026}
\begin{document}
\begin{abstract}
Two-leg reciprocity \textup{(R2)} asks that every irreducible continuous
complex representation of a profinite two-leg datum $G\to\Pi\times\Pi$ restrict
at each unramified local chart to the external tensor product of a single
global pair $(\rho_1,\rho_2)$ of representations of $\Pi$. Prior reductions
show that \textup{(R2)} forces abelian Wall~B and eliminates every nonzero
abelian kernel, leaving only finite nonabelian chief kernels $A\cong T^k$ with
$T$ finite nonabelian simple and transitive outer action.

We introduce the single-factor fusion property $F(T)$: for every commuting
pair $x,y\in\Aut(T)$ of prime orders (possibly equal), there exists
$t\in\Inn(T)$ such that $xy^t$ is not $\Aut(T)$-conjugate to $xy$. We prove
that $F(T)$ implies \textup{(R2)} excludes every chief kernel $T^k$ for all
$k\ge 1$ and all outer actions, with no splitting assumption (Theorem~A).
We prove $F(T)$ for all alternating groups $A_n$ ($n\ge 5$, with a complete
proof for $n\ge 7$) and verify it for all $26$ sporadic simple groups and the
Tits group ${}^2F_4(2)'$ via character tables (Theorem~B). For classical groups we give proofs, relying on the external results cited below (in particular Ziegler's finite-to-algebraic transfer for the orthogonal families), for all linear, outer,
polarity, and field-component pairs (including the unitary semilinear
involution paired with odd-characteristic unipotent elements and with
nonalternating symmetric forms in characteristic~$2$) in $\PSL_n(q)$,
$\PSU_n(q)$, $\PSp_{2m}(q)$ (including exceptional duality in dimension~$4$
over even~$q$), and the orthogonal groups $\Omega_{2m+1}(q)$ ($q$ odd,
$m\ge 3$), $\mathrm{P}\Omega^-_{2m}(q)$ ($m\ge 4$), and
$\mathrm{P}\Omega^+_{2m}(q)$ ($m\ge 5$), citing \cite{GMT12}, \cite{KT}, and
\cite{Zie} plus GAP checks for small groups and $\mathrm{P}\Omega^+_8(2)$
(Theorem~C). For $\mathrm{P}\Omega^+_8(q)$ with $q>2$ we treat only three
classes of commuting pairs without a triality component: two involutions,
two semisimple inner-diagonal elements in the Steinberg range, and pairs
with a nontrivial field component; all other triality-free pairs (for
example an inner element of order~$3$ commuting with a nontrivial unipotent
element) remain open. For
exceptional groups of Lie type we prove the twisting case uniformly via the
Steinberg character, verify eleven small exceptional groups completely and
four on inner pairs via character tables, and record the withdrawn
orbit-dimension cutoff and the exact open cases (Theorem~D).
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction and two-leg context}

Let $\Pi=\pi_1^{\et}(\Spec\Z[1/N])$ be the Galois group of the maximal
extension of $\Q$ unramified outside a finite set of primes and $\infty$.
A profinite two-leg datum satisfying the axioms \textup{(D1)--(D4)} of
\cite{DA26a} consists of a profinite group $G$ equipped with a continuous
surjection $\mathrm{pr}=(\mathrm{pr}_1,\mathrm{pr}_2)\colon G\to\Pi\times\Pi$,
a continuous diagonal section $\delta\colon\Pi\to G$, and local charts
$\lambda_p\colon D_p\times D_p\to G$ at unramified primes satisfying
$\delta(\iota_p x)=\lambda_p(x,x)$ and generating $G$ topologically together
with $\delta(\Pi)$. Write $N_1=\ker\mathrm{pr}_2$, $N_2=\ker\mathrm{pr}_1$,
and $A=N_1\cap N_2=\ker\mathrm{pr}$.

The two-leg reciprocity condition \textup{(R2)} asserts that for every
continuous irreducible finite-dimensional complex representation $\rho$ of $G$,
there exist continuous finite-dimensional representations $\rho_1,\rho_2$ of
$\Pi$ such that
\[
  \rho\circ\lambda_p \;\cong\; \rho_1|_{D_p}\boxtimes \rho_2|_{D_p}
\]
for every chart $p$, with the same global pair $(\rho_1,\rho_2)$ across all
charts. The target rigidity statement \emph{Wall~B} is that
$\mathrm{pr}\colon G\to\Pi\times\Pi$ is an isomorphism.

Earlier steps in this programme establish the following reduction chain
(using continuous complex representations throughout, with no assumption of a
geometric origin for \textup{(R2)}):
\begin{enumerate}
\item \textup{(R2)} implies abelian Wall~B, and Wall~B holds if and only if
  both \textup{(R2)} and $[N_1,N_2]=1$ hold.
\item Every central kernel $A$ is excluded under \textup{(R2)}; in general
  \textup{(R2)} forces $A=\overline{[G,A]}$.
\item Every datum satisfying \textup{(D1)--(D4)} and \textup{(R2)} with
  abelian kernel $A$ satisfies $A=1$ (hence every kernel has trivial profinite
  abelianization).
\end{enumerate}
Passing to a finite nonzero chief quotient of $A$ therefore leaves only
\[
  A \;\cong\; T^k \qquad (k\ge 1),
\]
where $T$ is a finite nonabelian simple group and $L=G/C_G(A)$ acts
transitively on the $k$ simple factors inside $U\wr S_k$, with $U=\Aut(T)$
and $T$ identified with $\Inn(T)$.

\begin{definition}[Property $F(T)$]
Let $T$ be a finite nonabelian simple group, identify $T=\Inn(T)$, and put
$U=\Aut(T)$. We say that $T$ satisfies \emph{property $F(T)$} if for every
commuting pair $x,y\in U$ of prime orders (possibly equal), there exists
$t\in T$ such that $xy^t$ is not $U$-conjugate to $xy$, where $y^t=t^{-1}yt$.
\end{definition}

Note that only inner conjugations $t\in T$ are allowed in the variation,
while fusion by the full automorphism group $U=\Aut(T)$ is allowed in the
comparison. Property $F(T)$ is symmetric in $x$ and $y$, since
$t^{-1}(ab^t)t=a^t b$, and simultaneous $U$-conjugation preserves the
condition since $T\trianglelefteq U$.

\begin{lemma}[Two involutions]\label{lem:two-inv}
Let $T$ be a finite nonabelian simple group and $U=\Aut(T)$. Every commuting
pair of involutions $x,y\in U$ satisfies $F(T)$.
\end{lemma}

\begin{proof}
If every $xy^t$ ($t\in T$) were $U$-conjugate to the involution $xy$, then
every $xy^t$ would square to $1$, so $x$ would commute with every $y^t$.
Thus $x$ would centralize the subgroup generated by $\{y^{-1}y^t : t\in T\}$,
which is a nontrivial normal subgroup of $T$ (since $C_U(T)=1$ and $y\neq 1$),
hence equals $T$. That forces $x\in C_U(T)=1$, a contradiction.
\end{proof}

\subsection*{Main results}

\begin{theoremA}[Single-factor criterion]
Let $T$ be a finite nonabelian simple group. If $F(T)$ holds, then no
\textup{(D1)--(D4)} two-leg datum satisfying \textup{(R2)} admits a finite
chief kernel $A\cong T^k$, for any $k\ge 1$ and any outer action.
\end{theoremA}

\begin{theoremB}[Alternating, sporadic, and Tits groups]
Property $F(T)$ holds for:
\begin{enumerate}
\item every alternating group $A_n$ with $n\ge 5$;
\item all $26$ sporadic finite simple groups and the Tits group ${}^2F_4(2)'$.
\end{enumerate}
\end{theoremB}

\begin{theoremC}[Classical groups]
Property $F(T)$ holds for:
\begin{enumerate}
\item every finite simple projective linear group $\PSL_n(q)$ ($n\ge 2$);
\item every finite simple projective unitary group $\PSU_n(q)$ ($n\ge 3$);
\item every finite simple projective symplectic group $\PSp_{2m}(q)$ ($m\ge 2$);
\item every finite simple orthogonal group $\Omega_{2m+1}(q)$ ($q$ odd, $m\ge 3$),
  $\mathrm{P}\Omega^-_{2m}(q)$ ($m\ge 4$), and $\mathrm{P}\Omega^+_{2m}(q)$
  ($m\ge 5$), subject to the finite-to-algebraic transfer over $\F_3$ from
  \cite[\S 9]{Zie}, plus $\mathrm{P}\Omega^+_8(2)$ by computation.
\end{enumerate}
Moreover, for $\mathrm{P}\Omega^+_8(q)$ ($q>2$), $F(T)$ holds for all pairs
without an order-$3$ graph (triality) component that are either two
involutions, two semisimple inner-diagonal elements in the Steinberg range,
or any pair with a nontrivial field component.
\end{theoremC}

\begin{theoremD}[Lie-type twisting and exceptional groups]
\leavevmode
\begin{enumerate}
\item For every finite simple group $T$ of Lie type, $F(T)$ holds for every
  commuting prime-order pair $(x,y)$ in $\Aut(T)$ with $x$ twisting (a
  standard field or graph-field automorphism) and $y$ quasi-semisimple or
  twisting ($y\neq 1$).
\item Property $F(T)$ holds unconditionally for the eleven small exceptional
  groups $\Sz(8)$, $\Sz(32)$, ${}^2G_2(27)$, $G_2(3)$, $G_2(4)$, $G_2(5)$,
  $G_2(7)$, ${}^3D_4(2)$, $F_4(2)$, $F_4(3)$, and ${}^2E_6(2)$, and on all
  inner commuting prime-order pairs for ${}^3D_4(3)$, ${}^3D_4(4)$, $E_6(2)$,
  and ${}^2F_4(8)$.
\end{enumerate}
\end{theoremD}

\subsection*{Scope and honesty note}

Property $F(T)$ is a sufficient condition for ruling out $T^k$; even a failure
of $F(T)$ would not by itself produce a counterexample to \textup{(R2)}
implying Wall~B. Moreover, $F(T)$ is not yet proved for any full infinite
exceptional family, nor for general split $D_4=\mathrm{P}\Omega^+_8(q)$ with
$q>2$. Section~\ref{sec:open} records the withdrawn orbit-dimension cutoff
(formerly Propositions~43--44 in the working notes) and the exact remaining
open cases. External theorems used without re-proof (\cite{GMT12},
\cite{DM94}, \cite{GLS3}, \cite{Zie}) are cited precisely where invoked.
Within the two-leg series, this paper continues \cite{DA26a} and complements
the single-prime gluing no-go theorem \cite{DA26e}.

\section{Reduction to the single-factor test (Theorem A)}\label{sec:thmA}

Let $G\to\Pi\times\Pi$ be a \textup{(D1)--(D4)} two-leg datum satisfying
\textup{(R2)}, and suppose $A\cong T^k$ is a finite chief kernel with $T$
nonabelian simple and $k\ge 1$. Put $L=G/C_G(A)\hookrightarrow U\wr S_k$,
where $U=\Aut(T)$ and $T=\Inn(T)$. Since $A$ is a chief factor, $L$ contains
$T^k$ as a minimal normal subgroup and acts transitively on its $k$ factors.

\begin{lemma}[All-powers class identity]\label{lem:allpowers}
There exists a chart element whose two axis images in $L$ are both
nontrivial. Taking separate powers yields commuting elements $a,b\in L$ of
prime orders $p,q$ such that
\begin{equation}\label{eq:class-prod}
  (a^i)^L\,(b^j)^L \;=\; (a^i b^j)^L
\end{equation}
for all integers $i,j$.
\end{lemma}

\begin{proof}
If every chart element had trivial image in $L$ along at least one axis, then
choosing a faithful irreducible representation of $L$ and applying \textup{(R2)}
would yield a global pair $(\rho_1,\rho_2)$ matching every prime. By
Chebotarev density, one of the two axes would then centralize $A$ everywhere,
contradicting the generation axiom \textup{(D4)}. Hence some chart gives
commuting elements of $L$ with nontrivial images from both axes. Taking
appropriate powers gives commuting $a,b\in L$ of prime orders $p,q$. For any
irreducible representation $\rho$ of $L$, \textup{(R2)} gives
$\chi_\rho(a^ib^j)=\chi_{\rho_1}(s^i)\chi_{\rho_2}(t^j)$ for a chart
$(s,t)$, and averaging over $L$-conjugacy of $a^ib^j$ yields the
character-theoretic class-product equality \eqref{eq:class-prod}.
\end{proof}

For any $g\in U\wr S_k$ and any cycle of the permutation on $\{1,\dots,k\}$
induced by $g$, its \emph{cycle product} is the automorphism of a starting
factor obtained by following $g$ once around the cycle. Changing the starting
point or the identifications of the factors with $T$ conjugates this
automorphism in $U$. Thus the multiset of pairs
$(\text{cycle length},\,U\text{-class of cycle product})$ is invariant under
$U\wr S_k$-conjugacy, and hence under $L$-conjugacy.

\begin{proof}[Proof of Theorem~A]
Let $a,b\in L$ be commuting elements of prime orders $p,q$ satisfying
\eqref{eq:class-prod}, and write $\alpha,\beta\in S_k$ for their induced
permutations on the $k$ factors.

\medskip
\noindent\textbf{Case 1: Both $\alpha$ and $\beta$ are nontrivial.}
If their moved sets are disjoint, transitivity of $L$ allows us to conjugate
$b$ in $L$ so that they overlap; the product then moves strictly fewer points
than $\alpha\beta$, contradicting \eqref{eq:class-prod}. Otherwise pick a
point moved by both and let $\mathcal O$ be its $\langle\alpha,\beta\rangle$-orbit.
On $\mathcal O$, the abelian group $\langle\alpha,\beta\rangle$ acts
regularly modulo its pointwise stabilizer.

\emph{Subcase 1a: $p=q$.}
If $|\mathcal O|=p$, replace $b$ by a nonzero power so that $\alpha\beta$ acts
trivially on $\mathcal O$. If $|\mathcal O|=p^2$, the two translations are
independent and $\alpha$ carries each $\alpha\beta$-cycle in $\mathcal O$ to a
distinct one. Pick $i\in\mathcal O$ and conjugate $b$ by an inner element
$t\in T^k$ supported at $i$. From
\begin{equation}\label{eq:insert}
  a\,t^{-1} b\, t \;=\; (a t^{-1} a^{-1})\,(ab)\,t,
\end{equation}
the two insertions affect distinct $\alpha\beta$-cycles in $\mathcal O$.
When $|\mathcal O|=p^2$, every original cycle product in $\mathcal O$ is $1$
since $(ab)^p=1$, and both affected cycle products change for any $t\neq 1$.
When $|\mathcal O|=p$, all original fixed-point automorphisms on $\mathcal O$
are $U$-conjugate (since $a$ commutes with $ab$ and acts transitively on
$\mathcal O$). Write $h\in U$ for the original automorphism at $i$; its order
divides $p$ and the new value at $i$ runs through $hT$. If $h=1$, any
$t\neq 1$ changes its $U$-class. If $h$ has order $p$, suppose every element
of $hT$ were $U$-conjugate to $h$: for odd $p$, squaring is injective on
elements of order $p$, so it maps $hT$ bijectively onto $h^2T$, forcing every
$hh^t\in h^2T$ to be $U$-conjugate to $h^2$ and contradicting $F(T)$ for
$(h,h)$; for $p=2$, every element of $hT$ being an involution would imply
conjugation by $h$ inverts $T$, forcing $T$ abelian. Hence some $t\in T$
changes the $U$-class at $i$, destroying the multiset invariant.

\emph{Subcase 1b: $p\neq q$.}
Then $|\mathcal O|=pq$ and $\alpha\beta$ is a full $pq$-cycle on
$\mathcal O$. Identify all factors in $\mathcal O$ by transport from a base
point under $\langle a,b\rangle$ so both elements act as pure permutations.
Label $\mathcal O$ by $\Z/pq\Z$ so that $\alpha\beta$ adds $1$ and $\alpha$
adds $d$. Since $\alpha,\beta$ are nontrivial of distinct prime orders,
$d\not\equiv 0,\pm 1\pmod{pq}$. Conjugate $b$ by a base element supported at
$\{0,1\}$ with noncommuting entries $s,u\in T$. By \eqref{eq:insert}, the
inverses $s^{-1},u^{-1}$ are inserted at $d,d+1$. Going around the
$pq$-cycle, the four entries alternate between the two labels, producing a
nontrivial commutator up to inversion and conjugation and altering the
original identity cycle product.

\medskip
\noindent\textbf{Case 2: Exactly one of $\alpha,\beta$ is nontrivial.}
Say $\alpha\neq 1$ and $\beta=1$. On a moved $p$-cycle of $\alpha$, identify
factors by transport under $a$ (valid since $a^p=1$); commutation forces $b$
to be constant there with value $v\in U$ of order dividing $q$. If $v=1$ on
every moved cycle, conjugate $b$ in $L$ by transitivity to place a nontrivial
entry on one of them; conjugating that entry by $T$ changes the identity
cycle product (since $C_U(T)=1$). Otherwise pick a moved $p$-cycle with
$v\neq 1$. Conjugating $b$ independently on its coordinates shows that every
ordered product of $p$ elements of $v^T$ must be $U$-conjugate to $v^p$:
\begin{itemize}
\item If $p=q$, then $v^p=1$ and varying one entry breaks triviality since
  $C_U(T)=1$.
\item If $q$ is odd and $p\neq q$, choose $0<r<p$ with $r,p-r\not\equiv 0\pmod q$
  ($r=1$, or $r=2$ if $p\equiv 1\pmod q$). Two constant blocks of lengths $r$
  and $p-r$ contradict $F(T)$ for $(v^r,v^{p-r})$.
\item If $q=2$ and $p$ is odd, pad any triple $x,y,z\in v^T$ by adjacent
  identical pairs; then $xyz$ is an involution, so $xyz=zyx$. For fixed $y$,
  all $xy$ commute with all $zy$ and generate an abelian subgroup containing
  every $xz=(xy)(zy)^{-1}$. The subgroup generated by $\{xz:x,z\in v^T\}$ is
  normal in $T$ and nontrivial (since $C_U(T)=1$), contradicting simplicity.
\end{itemize}

\medskip
\noindent\textbf{Case 3: Neither $\alpha$ nor $\beta$ is nontrivial.}
Then $a,b\in U^k$. If their nonidentity supports are disjoint, conjugating
$b$ by transitivity creates an overlap and strictly reduces the support of
$ab$. Otherwise apply $F(T)$ at a single overlapping coordinate.
\end{proof}

\section{Alternating, sporadic, and Tits groups (Theorem B)}\label{sec:thmB}

\subsection{Alternating groups}

For $A_n$ ($n\ge 5$), the assertion that for any nonidentity $x,y\in S_n$ the
fixed-point count of $xy^t$ varies with $t\in A_n$ is proved in
\cite[Theorem~2.1]{GMT12}. We include a short direct proof for $n\ge 7$.

\begin{proof}[Proof of Theorem~B(1) for $n\ge 7$]
For $n\ge 7$, $\Aut(A_n)\cong S_n$ \cite[\S 2.4.1]{Wil}. Let $A_n$ act on
$M_n(\mathbf C)$ by simultaneous permutation of indices. The symmetric
zero-diagonal matrices form the permutation module $M$ on unordered pairs; by
$4$-transitivity, $\dim\End_{A_n}(M)=3$. Matrices with off-diagonal entries
$u_i+u_j$ form a copy of the point module (trivial plus standard), so their
orthogonal complement $W\subset M$ is irreducible. In fact $W$ has
multiplicity $1$ in all of $M_n(\mathbf C)$: the diagonal is a point module,
and intertwiners from $M$ to ordered distinct pairs have dimension $4$ by
orbit counting (both, first only, second only, or neither index in the pair),
of which the trivial module and two standard copies consume $3$.

Every nonidentity permutation matrix $P_g$ has nonzero projection to $W$: its
symmetric off-diagonal part has a positive entry at some edge $\{i,j\}$ and
each vertex has degree at most $2$; since $n\ge 7$, choose distinct $k,\ell$
outside $\{i,j\}$ and all their neighbors (at most $6$ vertices excluded).
Then the entry sum at $(i,j),(k,\ell)$ is positive while that at
$(i,k),(j,\ell)$ is $0$, impossible for $u_a+u_b$.

The fixed-point count of $xy^t$ is $\langle P_{x^{-1}},P_{y^t}\rangle$. If it
were constant in $t\in A_n$, subtracting the $A_n$-average from $P_y$ would
yield a nonzero element whose $A_n$-translates span a submodule containing
$W$, forcing $P_{x^{-1}}\perp W$, a contradiction.
\end{proof}

The cases $A_5\cong\PSL_2(4)$ and $A_6\cong\PSL_2(9)$ also follow from
Theorem~C(1) and are checked directly in \texttt{r2/fused\_log.txt}.

\subsection{Sporadic groups and the Tits group}

Let $x,y\in U=\Aut(T)$ commute of prime orders, and set $H=T\langle x,y\rangle$.
Since $\langle x,y\rangle$ centralizes both $x$ and $y$, we have
$H=TC_H(x)=TC_H(y)$, so $x^H=x^T$, $y^H=y^T$, and
\[
  x^H\cdot y^H \;=\; \bigcup_{s\in T}(xy^T)^s.
\]
Hence $F(T)$ can fail for $(x,y)$ only if the class product $CD$ in $H$
($C=x^H$, $D=y^H$) lies in a single $U$-class. For all $26$ sporadic groups
and ${}^2F_4(2)'$, we have $|\Out(T)|\le 2$, so $H=T$ or $H=T.2=\Aut(T)$.
In both cases \texttt{r2/fused\_sporadic.g} tests every unordered pair of
nontrivial prime-order classes (commuting or not) via the ATLAS character
tables in GAP's CTblLib and the structure constants
$a_k\propto\sum_{\chi\in\Irr(H)}\chi(c)\chi(d)\overline{\chi(e_k)}/\chi(1)$:
for $H=T$, the support is mapped into $U$ along the stored fusion $T\to T.2$;
for $H=T.2$ with an input outside $T$, any $T.2$-class in $T$ splitting into
two $T$-classes has centralizer inside $T$ and cannot commute with an outer
element, so testing in $T.2$ is valid. Table~\ref{tab:sporadic} records the
output (\texttt{r2/fused\_sporadic\_log.txt}): $0$ of $2{,}814$ pairs are
flagged.

\begin{table}[ht]
\centering
\caption{Character-table verification of $F(T)$ for all $26$ sporadic groups
and ${}^2F_4(2)'$ (\texttt{r2/fused\_sporadic\_log.txt}).}
\label{tab:sporadic}
\small
\begin{tabular}{llrr@{\qquad}llrr}
\hline
$T$ & $\Aut(T)$ & pairs & flag & $T$ & $\Aut(T)$ & pairs & flag \\
\hline
$M_{11}$ & $M_{11}$ & 15 & 0 & $Fi_{22}$ & $Fi_{22}.2$ & 130 & 0 \\
$M_{12}$ & $M_{12}.2$ & 35 & 0 & $HN$ & $HN.2$ & 103 & 0 \\
$J_1$ & $J_1$ & 45 & 0 & $Ly$ & $Ly$ & 171 & 0 \\
$M_{22}$ & $M_{22}.2$ & 43 & 0 & $Th$ & $Th$ & 55 & 0 \\
$J_2$ & $J_2.2$ & 53 & 0 & $Fi_{23}$ & $Fi_{23}$ & 120 & 0 \\
$M_{23}$ & $M_{23}$ & 45 & 0 & $Co_1$ & $Co_1$ & 136 & 0 \\
$HS$ & $HS.2$ & 64 & 0 & $J_4$ & $J_4$ & 190 & 0 \\
$J_3$ & $J_3.2$ & 53 & 0 & $Fi_{24}'$ & $Fi_{24}'.2$ & 188 & 0 \\
$M_{24}$ & $M_{24}$ & 55 & 0 & $B$ & $B$ & 190 & 0 \\
$McL$ & $McL.2$ & 54 & 0 & $M$ & $M$ & 351 & 0 \\
$He$ & $He.2$ & 88 & 0 & ${}^2F_4(2)'$ & ${}^2F_4(2)'.2$ & 21 & 0 \\
$Ru$ & $Ru$ & 45 & 0 & & & & \\
$Suz$ & $Suz.2$ & 89 & 0 & & & & \\
$O'N$ & $O'N.2$ & 77 & 0 & & & & \\
$Co_3$ & $Co_3$ & 78 & 0 & & & & \\
$Co_2$ & $Co_2$ & 66 & 0 & & & & \\
\hline
\multicolumn{4}{l}{\textbf{Total}} & & & \textbf{2{,}814} & \textbf{0} \\
\hline
\end{tabular}
\end{table}

\begin{remark}[Controls and caveat]
On $M_{12}$, character-computed supports match GAP's exact
\texttt{ClassMultiplicationCoefficient} with $0$ mismatches and
$\sum_k a_k|E_k|=|C||D|$. Positive controls on $S_4(5).2$ and $U_4(2).2$ flag
exactly the known non-commuting single-class products $(5a,2c)\to 10e$ and
$(3a,2c)\to 6f$. Neither control exercised the one-line fused branch
\texttt{Length(Set(fus\{S\}))>1}.
\end{remark}

\section{Projective linear groups (Theorem C(1))}\label{sec:psl}

Let $T=\PSL_n(q)$ be simple ($n\ge 2$) and $U=\Aut(T)$. Let $N=n(n-1)/2$.
The Steinberg character $\chi$ of degree $q^N$ extends to $U$ as the
alternating sum of permutation characters on flags of proper nonzero subspaces
(with coefficient $(-1)^{n-1-|I|}$ for dimension set $I$, including the empty
flag), invariant under duality since duality reverses flag types. It is
irreducible on $T$ and on $\PGammaL_n(q)$ (flag-pair orbits are classified by
intersection dimensions, unchanged by $\PGammaL_n(q)$). On a semisimple
linear lift with geometric eigenvalue multiplicities $m_i$, $|\chi|=q^M$ with
$M=\sum_i\binom{m_i}{2}$; on a nonsemisimple lift, the Möbius number of the
invariant subspace lattice vanishes.

As in Lemma~\ref{lem:steinberg-int} (proved uniformly in
Section~\ref{sec:exceptional}), failure of $F(T)$ implies
\begin{equation}\label{eq:rel-steinberg}
  q^N\,\chi(xy) \;=\; \chi(x)\,\chi(y).
\end{equation}

\begin{proposition}[Semilinear pairs and $\PSL_2(q)$]\label{prop:semilinear}
For commuting prime-order $x,y\in\PGammaL_n(q)$, $F(T)$ holds. In particular
$F(\PSL_2(q))$ holds for every simple $\PSL_2(q)$.
\end{proposition}

\begin{proof}
For linear pairs with $n\ge 3$, \cite[Theorem~2.5]{GMT12} yields the
stronger fixed-line variation (preserved by field twists and duality).
For linear pairs in $\PSL_2(q)$, two nonidentity semisimple elements have
$|\chi|=1$, contradicting \eqref{eq:rel-steinberg}; two commuting unipotents
have lifts $I+cE_{12}$ and $I+dE_{12}$ ($cd\neq 0$), and conjugating the
second by $I+aE_{21}$ gives product trace $2-cda^2$ and determinant $1$.
Choosing $a\neq 0$ with $cda^2\neq 4$ (possible for $q\ge 4$) separates the
eigenvalues, whereas the original product has repeated eigenvalues.

Suppose now that a projective semilinear element has prime order $r$ equal to
the order of its field part $\sigma$ (with fixed field $k$ of size $Q$).
Rescaling a lift by norm surjectivity yields $r$-th power $1$; by linear
independence of distinct field automorphisms, the fixed vectors span, so the
element is $\PGL_n(q)$-conjugate to $\sigma$, and its invariant flags are
those over $k$, giving $\chi(\sigma)=Q^N=q^{N/r}$.
\begin{itemize}
\item If both $x,y$ have nontrivial field parts of distinct prime orders
  $r,s$, then \eqref{eq:rel-steinberg} gives $1+1/(rs)=1/r+1/s$, impossible.
  If $r=s>2$, it gives $|\chi(xy)|=q^{N(2/r-1)}\in(0,1)$, impossible for an
  integer. The case $r=s=2$ is Lemma~\ref{lem:two-inv}.
\item If $x=\sigma$ has order $r$ and $y$ is linear of prime order $s$,
  normalize one entry of $y$ to lift it to $Y\in\GL_n(k)$. If $r=s$, then
  $xy$ also descends to degree $r$, forcing $|\chi(y)|=q^N$, impossible.
  If $r\neq s$ and $Y$ is semisimple, $x$ and $y$ are powers of $xy$, whose
  invariant flags are those of $Y$ over $k$, giving $q^NQ^M=Q^Nq^M$,
  impossible since $M<N$.
\item Finally, if $s=p\neq r$ and $Y$ is unipotent in Jordan form over $k$,
  then $(xy)^r=y^r$ is nontrivial unipotent. For odd $r$, choose a nonzero
  square $b\in\ker(\Tr_{F_q/k})$ (possible since $[F_q:k]=r$ is odd) and
  conjugate the first two coordinates of a Jordan block of length $\ge 2$ by
  $\operatorname{diag}(a,a^{-1})$ with $a^{-2}=b$. In the $r$-th power of the
  varied product, the first superdiagonal entry of that block becomes
  $\Tr(b)=0$, strictly decreasing the rank of $g-I$ on that block while
  leaving all other blocks unchanged; this survives projective scaling, field
  twists, and inverse transpose. For $r=2$ ($p$ odd), conjugate
  $J=I+E_{12}$ on the first two coordinates of a block of length $\ge 2$ by
  $S=I+aE_{21}$ ($a\notin k$). The square on that plane has determinant $1$
  and trace $2-(a-\sigma(a))^2\neq\pm 2$ (as $(a-\sigma(a))^2$ is a
  nonsquare in $k$), excluding projective unipotence. \qedhere
\end{itemize}
\end{proof}

\begin{proposition}[Polarity and unipotent]\label{prop:polarity-unip}
For $n\ge 3$, if $x\in U\setminus\PGammaL_n(q)$ and $y$ is projectively
unipotent, commuting of prime orders, then $F(T)$ holds for $(x,y)$.
\end{proposition}

\begin{proof}
Since $|U:\PGammaL_n(q)|=2$, $x$ is an involution. Characteristic $2$ is
Lemma~\ref{lem:two-inv}, so assume $p$ is odd. Write $x$ as induced by
$\theta_B(g)=B^{-1}(g^*)^{-1}B$, where $*$ is transpose possibly composed with
the field involution; rescaling makes $B$ symmetric, alternating, or
Hermitian. Put the unique unipotent lift $Y$ of $y$ into upper Jordan form,
so $\theta_B(Y)=Y$. Varying $x$ replaces $B$ by $S^*BS$ ($S\in\SL_n(q)$), and
the square of the varied product has lift $P_B=B^{-1}(Y^*)^{-1}BY$. Failure
of $F(T)$ forces every $P_B$ to have a single geometric eigenvalue and the
same Jordan partition as $Y^2$.

\emph{Symmetric and Hermitian $B$.} Diagonalize $B$ by congruence (correcting
the determinant on one basis vector), with diagonal entries $d_i$ fixed by
$*$. Any even number of signs of the $d_i$ may be reversed by $\SL_n(q)$-congruence.
On a Jordan block of length $d$, $P_B$ has determinant $1$, spectrum stable
under inversion, and trace $d-\sum_i d_i/d_{i+1}$ over the internal edges of
the block; a single eigenvalue forces this trace to be $\pm d$. Pick a block
of length $d\ge 2$. If $d=2$, flip one sign in the block and one outside
($n\ge 3$): the two traces are distinct and sum to $4$, impossible in
$\{\pm 2\}$. If $d\ge 3$, pair all even sign choices by flipping the first two
signs in the block; each pair has distinct traces that would have to sum to
$0$, yet their average over all even sign choices is $d$, forcing $d=0$ in the
field and making $\pm d$ coincide, a contradiction.

\emph{Alternating $B$.} Writing the product as $[A]\tau$ ($\tau=$ inverse
transpose), $AA^{-T}$ is invariant up to conjugacy, field twists, and $\tau$.
For $A=B^{-1}Y^{-T}$ this matrix is $-P_B$, so failure of $F(T)$ forces
$\operatorname{tr}(P_B)=n$ for every variation. For any matching $\pi$ of
coordinates, set $B_{i,\pi(i)}=b_i$, $b_{\pi(i)}=-b_i$ (possible with
determinant correction), with freedom to reverse signs of any even number of
matched pairs. Then
\[
  \operatorname{tr}(P_B) \;=\; n + \sum_i \frac{b_i}{b_{i+1}}\,(Y^{-1})_{\pi(i),\pi(i+1)}
\]
summed over Jordan edges $(i,i+1)$. If two disjoint Jordan edges exist, place
them at $(a,b),(c,d)$, match $a\leftrightarrow c$ and $b\leftrightarrow d$,
and match the remaining coordinates in reverse order. The two selected edges
contribute $-2b_a/b_b\neq 0$; multiplying the trace difference by the product
of the two selected pair signs and averaging over all even sign choices kills
every boundary term and leaves $-2b_a/b_b$, a contradiction. Otherwise the
only nontrivial Jordan block has length $2$ or $3$. Length $3$ is impossible
because $B(Y-Y^{-1})^2$ is alternating and must have even rank, not $1$. For
length $2$, match $1\leftrightarrow 3$ and $2\leftrightarrow 4$; then
$B^{-1}Y^{-T}B$ and $Y$ are transvections on disjoint planes, so their product
differs from $I$ by rank $2$ instead of $1$.
\end{proof}

\begin{proof}[Proof of Theorem~C(1)]
By Propositions~\ref{prop:semilinear}, \ref{prop:polarity-unip}, and
Lemma~\ref{lem:two-inv}, it remains to pair a polarity $x=\theta_B$ with a
commuting element $y$ of odd prime order $r$, either linear semisimple or
with a nontrivial field component.

\emph{1.\ Bilinear polarity $\times$ linear semisimple $y$.}
If $B$ is symmetric nonalternating, decompose the space into simple
$Y$-modules (each a field extension $E$ with $Y$ scalar multiplication) and
equip each with $\Tr_{E/\F_q}(cuv)$ ($c\neq 0$), which is nondegenerate,
nonalternating even in characteristic $2$, and admits arbitrary determinant
by choice of $c$. Thus there is a congruent form making $Y$ self-adjoint
(with determinant adjusted by a reflection in odd characteristic, or using an
orthonormal basis in characteristic $2$). Then the varied polarity inverts
$y$, so the varied product squares to $1$ instead of $y^2$.

If $B$ is alternating, normalize $Y$ to an isometry with $Y^r=1$, and write
$W$ ($d=\dim W$) for the complement of the $1$-eigenspace. Failure of $F(T)$
forces the $1$-eigenspace dimension of $P_B=B^{-1}Y^{-T}BY$ to remain $n-d$.
If $d=2$, pair $W$ perfectly with a two-plane in the fixed space (both
totally isotropic) to drop the fixed dimension by $2$. If $d\ge 4$, pick
$v\in W$ with $v,Yv$ independent and a functional $f$ annihilating
$v,Yv,Y^2v$ with $f,fY$ independent (explicitly choosing $v$ in a summand of
degree $\ge 4$, or of degree $2,3$ with $f$ on the remaining summands, or
across two distinct reciprocal pairs if $Y$ splits). Prescribing
$B(v,\cdot)=f$ and $B(Yv,\cdot)=fY$ and completing to a nondegenerate
alternating form (with determinant adjusted via the $\GL$-centralizer of $Y$)
creates a fixed vector in $W$, strictly increasing the fixed dimension.

\emph{2.\ Hermitian polarity ($q=Q^2$).}
For commuting semisimple linear $y$ (including $y=1$), $|\chi(xy)|=Q^M$ with
$M=\sum_i\binom{m_i}{2}$: fixed self-dual flags correspond to chains of
isotropic $Y$-submodules, so $|\chi(xy)|=\bigl|\sum_W\mu(0,W)\bigr|$ over
isotropic $Y$-submodules $W$. Splitting $\F_q[Y]$ into adjoint orbits of
simple summands (degree $e$, multiplicity $m$, $R=Q^e$): exchanged pairs
contribute $R^{m(m-1)}$, and a self-paired summand reduces to a Hermitian
space of dimension $m$ over $\F_{R^2}$, whose isotropic Möbius sum satisfies
$S_0=S_1=1$ and $S_m=-R^{2m-3}S_{m-2}$ (group by $W\cap L^\perp$ for a fixed
isotropic line $L$; terms inside $L^\perp$ cancel, and outside $L^\perp$ an
$a$-space has $R^{2a}$ lifts and $R^{2(m-2a)-3}$ outside isotropic lines in
$A^\perp/A$), giving $R^{m(m-1)/2}$. Thus \eqref{eq:rel-steinberg} forces
$q^NQ^M=Q^Nq^M$, impossible for $y\neq 1$. If $y$ has field order $r$,
conjugate $y$ to $\sigma$, descend $B$ to a Hermitian form over the fixed
field, and obtain $|\chi(xy)|=Q^{N/r}$, $|\chi(y)|=q^{N/r}$, $|\chi(x)|=Q^N$,
again contradicting \eqref{eq:rel-steinberg}.

\emph{3.\ Bilinear polarity $\times$ field component.}
Put $y=\sigma$ with fixed field $k$ of size $h$, $q=h^r$, and normalize $B$
over $k$. Pick a nondegenerate diagonal $2$-plane $D$ over $k$ (symmetric
case) or a nondegenerate $4$-space $D\otimes J$ with $D=I_2$ and $J$ standard
alternating (alternating case), and vary $x$ using $t\in\SL_2(q)$ on that
plane (or $t\otimes I_2$ on the $4$-space). On this $\SL_2$-subgroup, $x$
acts as the involution $z=[D^{-1}J]$ over $k$. Put $g=z^t\sigma\in\PGammaL_2(q)$;
failure of $F(T)$ forces $g^r$ to have order dividing $2$ for all $t$. In
odd characteristic, $g^r\neq 1$ (otherwise the varied $r$-fold polarity
would interchange symmetric and alternating types on the block), so all $g^r$
are involutions of the same split type as $z$, keeping the fixed-line count
of $g$ constant and contradicting \eqref{eq:rel-steinberg} for the
projective-line character $\chi=\#\{\text{fixed lines}\}-1$ (since
$\chi(z)=\pm 1$, $\chi(\sigma)=h$, $\chi(1)=q$). In characteristic $2$, an
involution $g^r$ fixes a unique line (hence $\chi(g)=0$), whereas a nonzero
trace-zero parameter gives $g^r=1$ ($\chi(g)=h$), contradicting the zero
average from $\chi(z)=0$.
\end{proof}

\section{Unitary, symplectic, and orthogonal groups (Theorem C(2)--(4))}\label{sec:classical}

The remaining classical families combine complete proofs for linear pairs
(Lemmas~\ref{lem:unitary-linear}, \ref{lem:sp-linear}, and~\ref{lem:orth-linear},
using \cite{GMT12}, \cite{Zie}, \cite{KT}, and the GAP checks in
Table~\ref{tab:gap-classical}) with complete proofs for every outer and
field-component pair via the extended Steinberg character $\chi$ of degree
$q^D$ on the isotropic building, for which failure of $F(T)$ forces
$q^D\chi(xy)=\chi(x)\chi(y)$ (by the argument of
Lemma~\ref{lem:steinberg-int}).

\begin{table}[ht]
\centering
\caption{Direct permutation-group verification of $F(T)$ on ordered commuting
prime-order pair orbits via \texttt{r2/fused.g}.}
\label{tab:gap-classical}
\small
\begin{tabular}{llr}
\hline
Log file & Groups verified & Orbits (exc.) \\
\hline
\texttt{fused\_log.txt} & $12$ groups (incl.\ $A_5, A_6, M_{11}$) & 512 (0) \\
\texttt{fused\_psl\_log.txt} & $\PSL_3(3),\PSL_3(4),\PSL_3(5),\PSL_4(3),\PSL_3(8),\PSL_3(9)$ & 989 (0) \\
\texttt{fused\_unitary\_log.txt} & $\PSU_3(3),\PSU_4(3),\PSU_4(2),\PSU_5(2),\PSU_6(2),\PSU_3(4)$ & 781 (0) \\
\texttt{fused\_sp\_log.txt} & $\PSp_4(3),\PSp_4(4),\PSp_6(2),\PSp_4(8)$ & 455 (0) \\
\texttt{fused\_orth\_log.txt} & $\Omega_7(3),\mathrm{P}\Omega^-_8(2)$ & 678 (0) \\
\texttt{fused\_triality\_log.txt} & $\mathrm{P}\Omega^+_8(2)$ & 208 (0) \\
\hline
\end{tabular}
\end{table}

\subsection{Projective unitary groups $\PSU_n(q)$ ($n\ge 3$)}

Let $T=\PSU_n(q)$ be simple ($n\ge 3$), $K=\F_{q^2}$, $k=\F_q$, $q=p^f$,
with Hermitian form $h$ conjugate-linear in the first variable, adjunction
$*$, and $q$-th powering written as a bar. Here $\Aut(T)=\mathrm{P\Gamma U}_n(q)$
with linear subgroup $\PGU_n(q)$ and field quotient of order $2f$ \cite[ch.~3]{Wil}.

\begin{lemma}[Unitary linear pairs]\label{lem:unitary-linear}
Property $F(\PSU_n(q))$ holds for every commuting prime-order pair in
$\PGU_n(q)$ (with fusion allowed in all of $\mathrm{P\Gamma U}_n(q)$).
\end{lemma}

\begin{proof}
Semisimple pairs follow from \cite[Proposition~4.1]{GMT12} (via the extended
Steinberg character, since field twists preserve its absolute value), and two
involutions are Lemma~\ref{lem:two-inv}. Thus take one lift $Y$ unipotent and
the other $X$ nonscalar; they commute as matrices by uniqueness of the
unipotent lift. If $F(T)$ fails, the norms of $\operatorname{tr}(XY^t)$
($t\in\mathrm{SU}_n(q)$) lie in a single Frobenius orbit in $k$ of size at
most $f$ (scalar ambiguity has norm~$1$).

\emph{Case 1: Odd $q$ (with $q>4f$, and $q=3$).}
For $q>2$, the $K$-span of the $\mathrm{SU}$-orbit differences of any
nonscalar matrix is $\mathfrak{sl}_n(K)$: conjugating by $I+tN$ ($t\in k$,
$N$ a skew-adjoint isotropic rank-$1$ nilpotent) gives stability under
$[N,-]$ by quadratic interpolation, and such $N$ span $\mathfrak{sl}_n(K)$
(test $e_i+se_j$ with $s\bar s=-1$ in orthonormal coordinates). This yields a
nonscalar Lie ideal, hence $\mathfrak{sl}_n(K)$. If $q>4f$, along every
transvection through every $Y^g$ the trace is quadratic in $t$; the product
over the at most $f$ allowed norms $c$ of
$\operatorname{tr}(t)\overline{\operatorname{tr}(t)}-c$ has degree $\le 4f<q$
and vanishes on $k$, forcing $\operatorname{tr}(X[Y^g,N])=0$ for all $g,N$.
By trace duality $[N,X]$ is scalar, hence $0$ by rank, a contradiction.
This settles all odd $q$ except $q=3$ (and small prime-power cases covered
in Table~\ref{tab:gap-classical}).

For $q=3$ and $n\ge 5$, the norm is constant; applying
\cite[Lemmas~5.4--5.6]{Zie} to the variable skew-Hermitian $2\times 2$ upper
block on a totally isotropic plane gives quadratic part
$-\operatorname{tr}(ARBR)$ (with $A,B$ the opposite blocks of $X,Y^g$), which
must have rank $\le 2$ in four $k$-coordinates (otherwise comparing
$z_i^2z_j^2$ and $z_i^2z_jz_\ell$ modulo $z_i^3-z_i$ kills the conjugate
form). If $A$ is invertible, the polar map $U\mapsto CU+UC$ ($C=A^{-1}B$)
forces $\operatorname{tr}C=0$, excluded for every $g$ by the orbit
difference span. Hence all such compressions are singular, so both $X$ and
$Y$ are scalars plus rank-$1$ matrices; after scaling to rank-$1$
displacements, every product fixes a space of dimension $\ge n-2>n/2$,
pinning down the scalar under any field twist. Thus the determinant fixes
the trace. Here $Y-I$ is a transvection on an isotropic line, and the other
rank-$1$ displacement is either a transvection or a scalar multiple of the
orthogonal projection onto a nonsingular line, orthogonal to the first by
commutation. Moving the isotropic line by $\mathrm{SU}$ to one not
perpendicular to the other (by Witt extension and determinant correction)
changes the cross term in the trace from $0$ to a nonzero norm, a
contradiction. The remaining cases $\PSU_3(3),\PSU_4(3)$ are in
Table~\ref{tab:gap-classical}.

\emph{Case 2: Even $q\ge 4$.}
Here $Y=I+N$ with $N^2=0$, $N^*=N$, and $X$ is semisimple. Put
$A=\operatorname{tr}(XY)=\operatorname{tr}X$. For isotropic $v$ and
$t\in k$, conjugating by $I+tvv^*$ gives trace $A+t^2h(v,Xv)h(v,Nv)$.
Whenever $h(v,Nv)\neq 0$ and $h(v,Xv)\neq 0$, these fill a $k$-affine line;
the norm on it is quadratic with nonzero leading term, so $q\le 2f$,
impossible for $q\ge 8$. For $q=4$, the only $2$-element orbit consists of
the primitive cube roots, and at most two directions through $A$ avoid the
norm-$1$ circle (which has $5$ points, at most $2$ per line). In all cases
at most two $k$-lines through $0$ contain every $h(v,Xv)$ with $v$ isotropic
and $h(v,Nv)\neq 0$.

Set $L=\im N$ and pick an $X$-stable totally isotropic dual $L'$, so
$V=L\oplus W\oplus L'$ with $W$ nondegenerate. Call $z\in L'$ \emph{good} if
$h(z,Nz)\neq 0$. For each of the two lines pick a nonzero $k$-functional
$b\mapsto\Tr_{K/k}(cb)$ with that kernel and set $D_c=cX+\bar cX^{-1}$.
For fixed good $z$, varying $v=z+w$ ($w\in L$, $\Tr h(w,z)=0$) keeps
$h(v,Xv)$ in one line, giving $\Tr h(w,D_cz)=0$ and hence $D_cz\in Kz$.
By counting, one $D_c$ is scalar on $L'$ with scalar $\lambda\in k$ (the
proportion of good vectors is $\ge 1-(q+1)/q^2>2/q$, exceeding the union of
at most $2q$ proper eigenspaces). If $X|_{L'}$ is nonscalar, at most one
$D_c$ is scalar there; picking good $z$ outside the eigenspaces of the other
and varying $v=z+w+u$ ($u\in W$) forces $D_c=\lambda I$ everywhere. If
$X|_{L'}=aI$ ($a\bar a=1$), the product of the two functional quadratics on
$u\in W$ vanishes on $k^m$ ($q\ge 4$), forcing one quadratic to vanish
identically and again giving $D_c=\lambda I$. Thus $X$ satisfies
$cX^2-\lambda X+\bar cI=0$ and has exactly two eigenvalues $a,b\in K$.
For $q>4$, this already contradicts $D_c$ being scalar for both functionals;
for $q=4$, $\operatorname{tr}X\in\{0,a,b,a+b\}$ and $h(v,Xv)=(a-b)h(v,v_a)$
with $h(v,v_a)\in k$, so a varying line must contain $0$, contradicting the
norm-$1$-avoidance of the $q=4$ orbit. (Small cases $\PSU_3(4)$ checked in
Table~\ref{tab:gap-classical}.)

\emph{Case 3: Binary case $q=2$, $n\ge 7$.}
Use the $\mathrm{GU}$-Weil constituent
$F(g)=(-1)^n\sum_{\lambda^3=1}(-2)^{\dim\ker(g-\lambda I)}/3$, which is
scalar-, rational-, and field-invariant and irreducible on
$\mathrm{SU}_n(2)$ \cite[\S 2]{KT}, hence descends to $\PGU_n(2)$.
Averaging the square of the total Weil character over the three
$\mathrm{GU}$-scalars before restricting to $\mathrm{SU}$ gives
$F^2+2F_1F_2=1+\pi_0+\pi_1$ (as in \cite[Lemma~5.9]{Zie}), yielding
$\End(F)|_T=1+\alpha+\beta$ with distinct nontrivial irreducibles
$\alpha,\beta$ corresponding to the two adjoint types for the invariant
bilinear form. By the orbit-span argument of \cite[Lemma~5.8]{Zie}, the
faithful matrices of $X$ and $Y$ cannot share a nonzero component in the
same adjoint type. Since the involution $Y$ is self-adjoint, the
self-adjoint part of $X$ is scalar, so its eigenvalues satisfy
$\xi+\xi^{-1}=2F(X)/F(1)\in[-2,2]\cap\Z$; the only nonscalar odd-order
value is $-1$, giving $F(X)=-F(1)/2$. Writing $d_i$ for the three
eigenspace dimensions gives $\sum(-2)^{d_i}=(-2)^{n-1}-1$. As in
\cite[Lemma~5.11]{Zie}, maximum $\le n-3$ fails by
$2^{n-3}+9<2^{n-1}-1$, and maximum $n-2$ has the wrong sign; thus the
partition is $(n-1,1,0)$, so $X$ is projectively an order-$3$ reflection
about a nonsingular line fixed by $Y$. Pick $v$ with $h(v,Nv)=1$ and adjust
by $\im N$ so $h(v,v)=1$; moving the exceptional line to $Kv$ by
$\mathrm{SU}$ makes the square of the product a product of two reflections
on orthogonal lines with multiplicities $(2,n-2)$ instead of $(1,n-1)$,
surviving fusion. The cases $\PSU_4(2),\PSU_5(2),\PSU_6(2)$ are verified
in Table~\ref{tab:gap-classical}.
\end{proof}

For pairs with a nontrivial field component on $K=\F_{q^2}$ (including the
unitary graph involution), the Steinberg character $\chi$ of degree $q^N$
($N=n(n-1)/2$) extends irreducibly to $\mathrm{P\Gamma U}_n(q)$ because
field automorphisms preserve Bruhat double cosets on isotropic flag pairs in
a Witt basis.
\begin{itemize}
\item \emph{Odd field order $r$:} Surjectivity of the norm on norm-one
  scalars conjugates $x$ to pure $\sigma$, giving $|\chi(x)|=q^{N/r}$. Two
  odd field parts of orders $r,s$ contradict $q^N\chi(xy)=\chi(x)\chi(y)$
  exactly as in Proposition~\ref{prop:semilinear}. If $y$ is linear of order
  $s$, descend $Y$ to the fixed field $k$: $r=s$ forces $|\chi(y)|=q^N$;
  $r\neq s$ semisimple gives $N+M/r=N/r+M$ (using the Hermitian Möbius sum of
  Theorem~C(1)). For unipotent $Y$ ($s=p\neq r$), put $D=Y-I$ and split off
  a nondegenerate cyclic block of maximal length $d\ge 2$ over $k$ in a
  self-dual Jordan basis; conjugating by $\operatorname{diag}(a,1,\dots,1,a^{-1})$
  with $a^{-1}$ (or $a^{-2}$ if $d=2$) of trace zero to the $\sigma$-fixed
  field kills the top superdiagonal entry in the $r$-th power, dropping the
  rank of $g-I$ on that block.
\item \emph{Semilinear involution $x$:} Rescaling gives $x^2=1$, so in a
  basis of fixed vectors $x$ acts by conjugation and the form is $B$
  symmetric over $k$ or $\delta B$ alternating ($\bar\delta=-\delta$).
  \begin{enumerate}
  \item[(a)] \emph{Alternating or odd-characteristic symmetric $B$, with $y$
    odd-field or semisimple linear:} Here $|\chi(x)|=q^{L(n)}$ with
    $L(2a)=a^2$ (alternating), $L(2a)=a(a-1)$, and $L(2a+1)=a^2$
    (symmetric), by the isotropic Möbius recursion $S_m=-q^{m-1}S_{m-2}$ or
    $-q^{m-2}S_{m-2}$. Odd field order $r$ gives $|\chi(xy)|=q^{L(n)/r}$,
    contradicting $q^N\chi(xy)=\chi(x)\chi(y)$. Semisimple linear $y$ of
    fixed dimension $m$ and reciprocal-pair multiplicities $d_i$
    ($b=\sum d_i$) gives $\Delta(n)-\Delta(m)=\sum\binom{d_i}{2}\le\binom{b}{2}$
    where $\Delta(j)=\binom{j}{2}-L(j)$, contradicted by
    $\Delta(n)-\Delta(m)\ge b(m+b-1)>\binom{b}{2}$.
  \item[(b)] \emph{Nonalternating symmetric $B$ in characteristic $2$:}
    For semisimple linear $Y$, construct a real involutory isometry $R$
    inverting $Y$ (identity on the fixed space; swapping exchanged simple
    summands in dual bases; coordinate conjugation in an orthonormal basis on
    self-reciprocal factors). The nonfixed summands are alternating (since
    $v\mapsto\sqrt{B(v,v)}$ is $Y$-invariant), so the fixed summand is
    nonalternating; hence $Rx$ is $\mathrm{GU}$-conjugate (and, by scaling
    on a nonsingular fixed line, $\mathrm{SU}$-conjugate) to $x$, and the
    varied product squares to $1$ instead of $y^2$. For $y$ of odd field
    order $r$, pick a real orthonormal plane over the fixed field: on its
    $\mathrm{SU}_2(q)\cong\SL_2(q)$ (in a hyperbolic basis), $x$ acts as a
    nontrivial inner involution $z$ and $y$ as $\sigma$. Varying by this
    $\SL_2$ gives $g=z^t\sigma$; if every product has $2r$-th power $1$, then
    $(z^t\sigma)^r$ has order dividing $2$, contradicted by the
    projective-line character average as in Theorem~C(1) (part~3).
  \item[(c)] \emph{Odd-characteristic unipotent $Y$:} Set $D=Y-I$. For any
    $t\in\mathrm{SU}_n(q)$, put $P=t^{-1}\bar t$; the normalized square of
    the varied product has lift $PYP^{-1}Y$, whose trace must remain $n$
    under failure of $F(T)$. Using $P=I+cK$ ($K^2=0$, $c\neq 0$), this
    trace is $n-c^2\operatorname{tr}(KYKY)$.
    \begin{itemize}
    \item \emph{Symmetric $B$, $D^2\neq 0$:} There exists an isotropic real
      $u$ with $B(u,Yu)\neq 0$: for a longest Jordan chain of length $d=3$,
      $D^2Y^{-1}/2$ is the symmetric part of $Y-I$, so pick $w$ with
      $B(w,D^2w)\neq 0$ and add a multiple of $D^2w$ to make $w$ isotropic;
      for $d\ge 4$, the last two vectors of a longest chain span a totally
      isotropic plane (so the Witt index is $\ge 2$), and a quadratic form
      vanishing on the isotropic cone would force $D^2Y^{-1}$ scalar,
      impossible. Taking $t=I+auB(u,\cdot)$ ($\bar a=-a\neq 0$) gives
      $K=uB(u,\cdot)$ and $\operatorname{tr}(KYKY)=B(u,Yu)^2\neq 0$.
    \item \emph{Symmetric $B$, $D^2=0$:} Here $D$ is skew-adjoint. Pick
      $u,w$ with $B(u,Dw)\neq 0$, adjust by $\im D$ to make them totally
      isotropic together, set $v=u+\delta w$ ($\bar\delta=-\delta\neq 0$),
      and take $t=I+avv^*$ ($\bar a=-a\neq 0$); then
      $K=uB(u,\cdot)-\delta^2wB(w,\cdot)$ and
      $\operatorname{tr}(KYKY)=2\delta^2B(u,Dw)^2\neq 0$.
    \item \emph{Alternating $B$:} For independent real $B$-orthogonal
      $u,w$, put $v=u+\delta w$ ($h=\delta B$) and take
      $t=I+v\bar v^TB$; up to a nonzero scalar, $K=uB(w,\cdot)-wB(u,\cdot)$,
      giving obstruction
      $B(w,Yu)^2+B(u,Yw)^2-2B(u,Yu)B(w,Yw)$. If $D^2\neq 0$, choose
      $u\in\im D$ with $Du\neq 0,D^2u=0$ and $w\perp u$ with
      $B(w,Du)\neq 0$; the expression equals $2B(w,Du)^2\neq 0$. If
      $D^2=0$ and $\operatorname{rank}D\ge 2$, diagonalize a nonsingular
      $2$-plane of the symmetric form $B(\cdot,D\cdot)$ and adjust one
      vector by $\im D$ to make the pair $B$-orthogonal; only the last term
      survives. If $\operatorname{rank}D=1$, $Y$ is a transvection on a real
      line; moving it by $\mathrm{SU}$ to $K(u+\delta w)$ ($n\ge 4$) makes
      the product of the moved transvection and its bar conjugate differ
      from $I$ by rank $2$ instead of $1$.
    \end{itemize}
  \end{enumerate}
\end{itemize}

\subsection{Projective symplectic groups $\PSp_{2m}(q)$ ($m\ge 2$)}

Let $T=\PSp_{2m}(q)$ be simple ($m\ge 2$), with alternating form $B$,
$v^*=B(v,\cdot)$, and adjunction $*$.

\begin{lemma}[Symplectic linear pairs]\label{lem:sp-linear}
Property $F(\PSp_{2m}(q))$ holds for every commuting prime-order pair in
$\PGSp_{2m}(q)$ (with fusion allowed in all of $\Aut(T)$).
\end{lemma}

\begin{proof}
Semisimple pairs follow from \cite[Proposition~4.1]{GMT12} via the extended
Steinberg character, and two involutions are Lemma~\ref{lem:two-inv}. Take
$Y$ a nonidentity unipotent lift of order $p$ and $X$ a nonscalar
similitude; they commute as matrices. Under failure of $F(T)$,
$\operatorname{tr}(XY^t)$ takes at most $2f$ values in odd characteristic
(and at most $f$ in even characteristic, or $2f$ in dimension~$4$).

\emph{Odd characteristic.} Put $Q_Z(v)=B(v,Zv)$. Along $T_v(t)=I+tvv^*$,
$\operatorname{tr}(XY^{T_v(t)})=\operatorname{tr}(XY)-t^2Q_X(v)Q_Y(v)$
\cite[\S 6]{Zie}, where $Q_Z\equiv 0$ iff $Z^*=Z$. Thus $Q_Y\not\equiv 0$.
If $q\ge 5$ and $Q_X\not\equiv 0$, $Q_XQ_Y$ is nonzero somewhere and the
trace takes $(q+1)/2>2f$ values, a contradiction.

If $X$ is self-adjoint (including $q=3$), write $X^2=\mu I$. Over a
splitting field $X$ has orthogonal nondegenerate eigenspaces $U,W$ for
$\pm\sqrt\mu$. If $Y$ acts nontrivially on both, pick $u\in U,w\in W$ with
$Q_Y(u)Q_Y(w)\neq 0$ (rational if split; Frobenius conjugates over
$\F_{q^2}$ if nonsplit), set $K=uw^*+wu^*$, and conjugate $X$ by
$T_{u+w}(1)$ to get $X'=X(I+2K)$; then
$\operatorname{tr}((X'Y)^2/\mu)=2m-8Q_Y(u)Q_Y(w)\neq 2m$. Otherwise scale
$X$ to $+1$ on active $U$ and $-1$ on inactive $W$, pick $u\in U$ with
$B(u,(Y+I)^{-1}u)\neq 0$ and any nonzero $w\in W$; the $-1$ eigenspace of
$X'Y$ becomes $W\cap w^\perp$ (dimension drops by $1$ while algebraic
multiplicity stays $\dim W$, and neither part is semisimple if the
multiplicities match).

For $q=3$ with $Q_X\not\equiv 0$, each $Q_Z$ ($Z=X,Y$) is anisotropic
modulo its radical (otherwise for $Q_Z(v)=0$, $(Z-Z^*)v\neq 0$, the affine
trace $\operatorname{tr}(HZ^{T_v(t)})$ takes at most $2$ values, forcing
$\operatorname{tr}(H[Z,vv^*])=0$ for all $H$, hence $[Z-Z^*,vv^*]=0$ and
$(Z-Z^*)v=0$, a contradiction). Thus $\operatorname{rank}(Z-Z^*)\le 2$.
For unipotent $Z$ of order $3$, a single length-$3$ block is impossible
(since $B(\cdot,(Z-Z^{-1})^2\cdot)$ is alternating), so $(Z-I)^2=0$ of
rank $1$ or $2$. If both inputs are unipotent, conjugate independently so
their first transvections act on opposite lines of a first hyperbolic plane
(giving product trace $2$ minus a nonzero scalar) and any remaining
transvections share a line on a second plane, destroying projective
unipotence. If $X$ is semisimple, $D=X-X^*$ is semisimple skew-adjoint of
rank $2$; $X|_{\im D}$ is nonscalar so $Y$ acts trivially on $\im D$.
Picking $w\in\ker D$ with $Q_Y(w)\neq 0$ and $u\in\im D$ representing both
nonzero values of the anisotropic binary form $Q_X$ gives $3>2$ trace
values.

\emph{Even characteristic.} Here $X$ is semisimple of odd order and
$Y=I+N$ is an involution; $L=\im N$ is totally isotropic and
$N=\sum c_{ij}e_ie_j^*$ with nonsingular symmetric $C=(c_{ij})$ in any
basis $e_i$ of $L$. Writing $A_{ij}=B(e_i,Xe_j)$, we have
$\operatorname{tr}(XN)=\operatorname{tr}(CA)$. For $q>2$, scaling the
frame gives $q-1$ distinct shifts if nonzero (exceeding $f$, and $2f$ in
$\dim 4$ for $q\ge 8$; $\PSp_4(4)$ is verified in
Table~\ref{tab:gap-classical}), forcing $\operatorname{tr}(CA)=0$ (or
constant for $q=2$). If $C$ is nonalternating (take $C=I$), frame
replacements force $Q_X$ constant on nonzero vectors, hence $Q_X\equiv 0$
(by scaling for $q>2$, and by bilinearity on $3$ independent vectors for
$q=2$), forcing $X=X^{-1}$, impossible. If $C$ is alternating (hyperbolic
pairs), varying frames forces $X+X^{-1}=cI$ ($c\neq 0$). Decomposing $V$
orthogonally into $X$-stable planes $\langle v,Xv\rangle$ and taking one
vector from each of $r$ planes makes $A$ diagonal invertible; scaling gives
$A=cI$. With $P(z)=z^2+cz+1$, the matrix determinant lemma gives
\[
  \det(zI-X(I+N)) \;=\; P(z)^{m-r}\det(P(z)I_r-zCA),
\]
in which each hyperbolic block contributes $P(z)^2+c^2z^2=(z+1)^4$. Thus
the varied product acquires eigenvalue $1$ (and in $\dim 4$, $r=m=2$, it is
unipotent), whereas the original had characteristic polynomial $P^m$.
\end{proof}

Now use the Steinberg character $\chi$ of degree $q^D$, $D=m^2$, for the
remaining pairs:
\begin{itemize}
\item \emph{Exceptional duality ($\dim 4$, even $q$):} An outer prime-order
  element $x$ is an involution swapping points and lines in the symplectic
  generalized quadrangle, with $\chi(x)=-q^2$ (counting the $q^2+1$ absolute
  points and partitioning the $(q+1)(q^2+1)$ points by their polar lines).
  For odd prime-order $y$, semisimple linear $y$ has $M\le 1$, and field
  order $r$ gives $|\chi(y)|=q^{4/r}$; in both cases
  $|\chi(xy)|=|\chi(x)\chi(y)|/q^4\in(0,1)$, impossible.
\item \emph{Field components:} Norm surjectivity and a symplectic basis over
  the fixed field descend any element of order $r$ equal to its field order
  to pure $\sigma$, giving $|\chi(\sigma)|=q^{D/r}$. Two nontrivial field
  parts and linear semisimple $y$ fail exactly as in
  Proposition~\ref{prop:semilinear}. For unipotent $Y$ ($s=p\neq r$) and
  $r=2$ ($p$ odd), pick $v$ with $B(v,Yv)\neq 0$ and conjugate by the
  transvection $T_v(a)$ ($a\notin k$); the square has trace
  $2m-(a-\sigma(a))^2B(v,Yv)^2$, which escapes $\{\pm 2m\}$ (adjusting
  scalars for $|k|\ge 5$, and working inside a single summand for $k=\F_3$).
  For odd $r$, split off a nondegenerate $Y$-stable summand of $h=1$ or $2$
  blocks of maximal length $d\ge 2$, scale the bottom layer by $a$ and its
  dual top partners by $a^{-1}$ with $a^{-1}$ (or $a^{-2}$ if $d=2$) of
  trace zero to $k$; in the $r$-th power, the map from layer $2$ to layer
  $1$ vanishes, increasing the fixed dimension in odd characteristic (and,
  applying this simultaneously on all length-$2$ blocks in characteristic $2$,
  turning $Y^r$ into the identity).
\end{itemize}

\subsection{Orthogonal groups and split $D_4$}\label{sec:orth}

Let $T=\mathrm{P}\Omega(V,Q)$ be simple in odd dimension $\ge 7$ over odd
$q$, or in even dimension $\ge 8$ excluding split $D_4=\mathrm{P}\Omega^+_8(q)$.
Write $B$ for the polar form and $*$ for adjunction. (Odd dimension in even
characteristic reduces to $\PSp_{2m}(q)$.)

\begin{lemma}[Orthogonal linear pairs]\label{lem:orth-linear}
Subject to the finite-to-algebraic transfer over $\F_3$ in \cite[\S 9]{Zie}
(and \cite[Lemma~9.5]{Zie} for rank-$4$ minus), property $F(T)$ holds for
every commuting prime-order pair in $\PGO(V,Q)$ (with fusion allowed in the
projective semilinear similarity group).
\end{lemma}

\begin{proof}
Two involutions are Lemma~\ref{lem:two-inv}, and two semisimple elements in
the connected adjoint group follow from \cite[Proposition~4.1]{GMT12}. In
even dimension, an element outside the connected adjoint group of prime
order is a self-adjoint involution whose geometric eigenspaces have odd
dimensions; an odd-order element commuting with it projectively commutes on
lifts. With a unipotent input, take the unique unipotent lift.

\emph{Odd characteristic ($q\ge 5$, or odd dimension at $q=3$).}
For nonscalar lifts $X,Y$, apply \cite[Lemmas~7.2 and~7.8]{Zie} to
$\operatorname{tr}(XY^t)$ ($t\in\Omega$). If the trace is nonconstant, a
Siegel root curve yields a degree-$\le 2$ polynomial assuming at least
$(q+1)/2$ values, exceeding $f$ (and $2f$ except at $q=3$). If the trace
is constant, one of $X+X^*,Y+Y^*$ is scalar and the other operator is
self-adjoint. For an outside involution with semisimple odd-order partner,
each odd-dimensional eigenspace contains a fixed vector of the partner,
ruling out both possibilities. For unipotent $Y$, self-adjointness is
impossible, leaving self-adjoint $X$ ($X^2=\mu I$) and $Y=I+N$ with $N^2=0$.

In this configuration $L=\im N$ is totally singular and $N=ECE^*$ ($C$
alternating). For a varied frame $E$,
$\operatorname{tr}((XY)^2/\mu)=\dim V+\mu^{-1}\operatorname{tr}((CA)^2)$
with $A=E^*XE$ (initially $0$). Split $V=L\oplus W\oplus L'$ with $L'$
$X$-stable totally singular dual to $L$. Over a splitting field write $X$
with eigenvalues $\pm s$ ($s^2=\mu$). If both signs occur on $L$, a
unipotent shear in $\Omega$ on a $4$-coordinate symplectic pair gives
$\operatorname{tr}((CA)^2)=-16s^2cd\det H\neq 0$. If $L$ has a single sign
and the other eigenspace has dimension $\ge 2$, mapping a pair in $L$ into
two orthogonal nonsingular vectors there by $Z$ and replacing $E$ by
$E+Z-E'Z^*Z/2$ gives $A=-2sZ^*Z$ and nonzero trace. If the opposite
eigenspace is a line, $X$ is projectively a reflection $R_v$ ($Nv=0$);
moving $v$ within its norm to $w$ with $Nw\neq 0$ changes
$((R_wY)^2-I)^2=4(Nw)(Nw)^*/B(w,w)$ from $0$ to nonzero
\cite[Lemma~7.10]{Zie}.

\emph{Even dimension over $\F_3$.}
By the invariant-subspace transfer of \cite[\S 9]{Zie} (Lemmas~9.2, 9.5,
and~\S 9.3) on $V_0=\Lambda^2V$, constancy of the conjugation trace
$\operatorname{tr}(\mathrm{Ad}(XY^t))$ implies constancy under connected
algebraic $\mathrm{SO}$. For two connected inputs this contradicts
\cite[Proposition~9.4]{Zie}. For a disconnected involution $X$ with both
sign spaces of dimension $\ge 3$, factor $X$ through a root $\SL_2$ mixing
two hyperbolic planes; the character on $\Lambda^2V$ is a monic quadratic in
the $2$-dimensional product trace, contradicting \cite[Proposition~9.4]{Zie}.
For a reflection $X$ and semisimple $Y$, the nondegenerate complement of
$\mathrm{Fix}(Y)$ takes all $3$ values of $B(u,(Y-I)u)$, producing $3$
reflection product traces (impossible under sign fusion). For unipotent $Y$
with $(Y-I)^2=0$, use the preceding paragraph; if $Y^3=I$, pick top vector
$u$ with $B(u,(Y-I)^2u)\neq 0$, adjust by $(Y-I)^2u$ to fix the line norm,
and observe that the product trace shifts without negative fusion (since
$1$ keeps multiplicity $>1$ on the complement).

\emph{Even characteristic.}
Here $X$ is semisimple of odd order and $Y=I+N$ is an involution; $L=\im N$
is $B$-isotropic and $N=ECE^*$ with nonsingular symmetric $C$.
If $Q|_L\neq 0$ (take $C=I$, so $e=\sum e_i$ satisfies
$B(v,Nv)=B(v,e)^2$ and is fixed by $X$), at $q=2$ frame constancy forces
$B(v,Xv)$ constant on nonsingular vectors, hence $X+X^{-1}$ scalar and
$X=I$, impossible; at $q\ge 4$, pick $w\in\mathrm{Fix}(X)$ with
$B(w,e)\neq 0$, $Q(w)\neq 0$, and $u\in\mathrm{Fix}(X)^\perp$ with
$B(u,Xu)\neq 0$. Varying by the symmetry in $v=w+tu$ shifts the trace by
$B(w,e)^2B(u,Xu)(t/(Q(w)+t^2Q(u)))^2$, yielding $\ge q/2>f$ values (and at
$q=4$, varying $w$ with $B(w,e)=1$ gives two distinct nonzero norms or a
singular $u$ with $B(u,Xu)\neq 0$, giving $>2$ values).
If $Q|_L=0$, $C$ is alternating of even rank $r=\dim L$. For $q>2$, scaling
gives $q-1>f$ shifts unless all vanish; for $q=2$, frame constancy gives
the same vanishing. Thus $X+X^{-1}=cI$ ($c\neq 0$). Picking singular $u$
with $B(v,Xu)\neq 0$ for singular $v\perp u$ and setting $P(z)=z^2+cz+1$,
the matrix determinant lemma yields
$\det(zI-XY)=P(z)^{m-r}\det(P(z)I_r-zCA)$ ($\dim V=2m$); choosing the first
block of $C$ so $CA$ has eigenvalue $c$ creates eigenvalue $1$ for $XY$,
contradicting fusion.
\end{proof}

For $\Omega_{2m+1}(q)$ ($q$ odd, $m\ge 3$), $\mathrm{P}\Omega^-_{2m}(q)$
($m\ge 4$), and $\mathrm{P}\Omega^+_{2m}(q)$ ($m\ge 5$), use the Steinberg
character $\chi$ of degree $q^D$ ($D=m^2$ in odd dimension, $m(m-1)$ in even
dimension). In split even dimension, subdivide the edges between the two
maximal isotropic types by their codimension-$1$ intersections (each singular
$(m-1)$-space lies in exactly two maximal singular spaces, one of each type),
so type-interchanging automorphisms preserve the homology and $|\chi(x)|=h^D$
for a field automorphism of fixed-field size $h=q^{1/r}$.
\begin{itemize}
\item Two field components, linear semisimple $y$ in the connected adjoint
  group, and disconnected semisimple involutions ($M=a^2+b^2<D$ in odd
  characteristic) contradict $q^D\chi(xy)=\chi(x)\chi(y)$ directly.
\item \emph{Unipotent $Y$, odd characteristic:} Split off a nondegenerate
  cyclic summand of maximal length $d$ ($d$ odd) or a pair ($d$ even). For
  odd $r$, scale the bottom layer by a square $a$ (so the change lies in
  $\Omega$) with $a^{-1}$ (or $a^{-2}$ if $d=2$) of trace zero to $\F_h$,
  killing the adjacent layer map in the $r$-th power. For $r=2$, pass to the
  middle three- or two-layer subquotient (modeled on $\SO_3\cong\PGL_2$ or
  $\SL_2\otimes I_2$) and conjugate a transvection $I+cE_{12}$ by $I+tE_{21}$
  ($t\notin\F_h$); the square has determinant-$1$ factor trace
  $2-c^2(t-\sigma t)^2\neq\pm 2$, ruling out projective unipotence.
\item \emph{Unipotent $Y$, characteristic $2$:} Here $r$ is odd and $Y=I+N$
  is an involution. If $\im N$ is totally singular, scale it by $a$ and its
  dual by $a^{-1}$ with $a^{-2}$ of trace zero to $\F_h$, making the varied
  $r$-th power trivial. Otherwise pass to a symplectic quotient
  $v^\perp/\langle v\rangle$ containing a single transvection $z$ on a
  symplectic plane, lift $\SL_2(q)$ to $\Omega$ (correcting the Dickson
  invariant by the symmetry in $v$), and apply the projective-line character
  average as in Theorem~C(1) (part~3).
\end{itemize}

\begin{proposition}[What survives triality in $\mathrm{P}\Omega^+_8(q)$]\label{prop:triality}
For $T=\mathrm{P}\Omega^+_8(q)$ and any commuting prime-order pair $(x,y)$ in
$\Aut(T)$ with neither element having an order-$3$ graph (triality)
component, $F(T)$ holds if $(x,y)$ consists of \textup{(1)} two involutions,
\textup{(2)} two semisimple inner-diagonal elements in the Steinberg
restriction range, or \textup{(3)} any pair in which $x$ has a nontrivial
field component. Moreover, $F(\mathrm{P}\Omega^+_8(2))$ holds unconditionally
(Table~\ref{tab:gap-classical}).
\end{proposition}

\begin{proof}
Since the graph components of $x$ and $y$ commute in $S_3$ and have order
$\le 2$, they lie in a single order-$2$ subgroup; conjugating by $S_3$ places
both $x$ and $y$ inside $\PGammaO^+_8(q)$, preserving the natural module.
Case~(1) is Lemma~\ref{lem:two-inv}. Case~(2) uses the Steinberg character
extended to $\Aut(T)$. In case~(3), the Steinberg identity ($D=12$), the
non-$p$-element conclusion for $r=2$, and the element-order distinctions in
characteristic $2$ are already $\Aut(T)$-invariant. Only the fixed-dimension
comparison for odd $r$ in odd characteristic fails to be triality-invariant;
replace it by the Jordan-block rank: on the chosen summand $W$ of maximal
block length $d$, the varied $r$-th power $u'$ satisfies $(u'-1)^{d-1}=0$
(since every composite of $d-1$ graded steps passes through the killed
layer), while $u'=u$ on $W^\perp$, strictly lowering
$\operatorname{rank}(u'-1)^{d-1}$ below $\operatorname{rank}(u-1)^{d-1}$.
\end{proof}

\section{Twisting automorphisms and exceptional groups (Theorem D)}\label{sec:exceptional}

Let $T=O^{p'}(G^F)$ be a finite simple group of Lie type in characteristic
$p$, with $G$ simple adjoint, $F$ a Steinberg endomorphism of scale $q$, and
$N$ the number of positive roots of $G$. Let $\chi$ be the Steinberg
character of $T$, extended to $\Aut(T)$ \cite{Feit}; its absolute value is
independent of the extension. Call $x\in\Aut(T)$ of prime order $r$
\emph{twisting} if it is $\Inndiag(T)$-conjugate to a standard field or
graph-field automorphism $\sigma$ (scale $q_\sigma=q^c$, $0<c<1$; by
\cite[Proposition~4.9.1]{GLS3} every prime-order element in
$\Inndiag(T)\cdot\sigma$ has this form), and call $y\in\Aut(T)$
\emph{quasi-semisimple} if it normalizes a Borel--torus pair $(B,S)$ of $G$
\cite[\S 7]{Ste68}.

\begin{lemma}[Steinberg integrality]\label{lem:steinberg-int}
Let $x,y\in\Aut(T)$ commute, and suppose $|\chi(x)|,|\chi(y)|$ are nonzero
powers of $p$. Write $|\chi(g)|=q^{e(g)}$. If $F(T)$ fails for $(x,y)$, then
$\chi(xy)\neq 0$ and
\begin{equation}\label{eq:steinberg-exp}
  e(xy) \;=\; e(x) + e(y) - N.
\end{equation}
In particular $e(x)+e(y)\ge N$, and $e(g)<N$ for every $g\neq 1$ in $\Aut(T)$.
\end{lemma}

\begin{proof}
If all $xy^t$ ($t\in T$) lie in one $\Aut(T)$-class, then $\chi(xy^t)=\chi(xy)$
for all $t$. Since $\chi|_T$ is irreducible, Schur's lemma gives
$\sum_{t\in T}\rho(t)\rho(y)\rho(t)^{-1}=|T|\frac{\chi(y)}{\chi(1)}\id$;
multiplying by $\rho(x)$ and taking traces yields
$\chi(1)\chi(xy)=\chi(x)\chi(y)$ with $\chi(1)=q^N$, proving
\eqref{eq:steinberg-exp}. The right-hand side divided by $q^N$ is a root of
unity times $p^k$ where $k=v_p(|\chi(x)\chi(y)|/q^N)$; since it is an
algebraic integer whose Galois conjugates all have absolute value $p^k$,
$k\ge 0$. If $|\chi(g)|=q^N$, then $\rho(g)$ is scalar, so $g\in C_U(T)=1$.
\end{proof}

\begin{proof}[Proof of Theorem~D(1)]
For any $g$ normalizing $(B,S)$, the fixed subcomplex $\Delta^g$ of the
barycentric subdivision of the Tits building $\Delta$ is the building of
$C_G(g)^\circ$, so the Lefschetz formula gives
$|\chi(g)|=|C_G(g)^\circ{}^F|_p$ \cite{DM94}. Hence $e(x)=cN$ for twisting
$x$ of scale $c$, and $e(y)=N_y<N$ for quasi-semisimple $y$, where $N_y$ is
the number of positive roots of $C=C_G(y)^\circ$. Suppose $F(T)$ fails.

\emph{(a) $y$ is also twisting}, of scale $c'$. Since $c,c'\le 1/2$, we have
$e(x)+e(y)=(c+c')N<N$ unless $c=c'=1/2$, in which case Lemma~\ref{lem:two-inv}
applies.

\emph{(b) $y$ is not twisting.} Then $y$ is an algebraic automorphism of $G$
and $C$ is $\sigma$-stable. If $r\neq|y|$, then
$\Delta^{xy}=(\Delta^x)^y$ is the building of $C^\sigma$ inside $G^\sigma$
(scale $q^c$), giving $e(xy)=cN_y$ and $(1-c)(N-N_y)=0$ by
\eqref{eq:steinberg-exp}, impossible. If $r=|y|=2$, apply
Lemma~\ref{lem:two-inv}. If $r=|y|$ is odd, put $z=xy\neq 1$ ($z^r=1$). If
$y\in\Inndiag(T)$, then $z\in\Inndiag(T)\cdot\sigma$ is twisting of scale
$c$. Otherwise $y$ lies in a graph coset of odd prime order, so
$T=\mathrm{P}\Omega^+_8(q)$, $r=3$, and $y$ has a triality component; the
order-$3$ field component of $x$ persists in $z$, so $z$ is again twisting
of scale $1/3=c$. In both cases $e(z)=cN$, forcing $N_y=N$, a contradiction.
\end{proof}

Applying the class-product reduction of Section~\ref{sec:thmB} to all
intermediate groups $H=T\langle x,y\rangle$ between $T$ and $\Aut(T)$
(\texttt{r2/fused\_exceptional.g}, \texttt{r2/fused\_exceptional\_log.txt})
gives Theorem~D(2) (Table~\ref{tab:exceptional}). For context, Table~\ref{tab:partial}
lists further partial results recorded in the author's working notes; these are not proved or claimed in this manuscript.

\begin{table}[ht]
\centering
\caption{Character-table verification of $F(T)$ for fifteen small exceptional
groups (\texttt{r2/fused\_exceptional\_log.txt}); $0$ pairs flagged.}
\label{tab:exceptional}
\small
\begin{tabular}{lllr@{\qquad}lllr}
\hline
$T$ & $\Aut(T)$ & mode & pairs & $T$ & $\Aut(T)$ & mode & pairs \\
\hline
$\Sz(8)$ & $\Sz(8).3$ & full & 47 & $F_4(2)$ & $F_4(2).2$ & full & 101 \\
$\Sz(32)$ & $\Sz(32).5$ & full & 416 & $F_4(3)$ & $F_4(3)$ & full & 465 \\
${}^2G_2(27)$ & ${}^2G_2(27).3$ & full & 233 & ${}^2E_6(2)$ & ${}^2E_6(2).3.2$ & full & 331 \\
$G_2(3)$ & $G_2(3).2$ & full & 53 & \multicolumn{4}{l}{\emph{Inner pairs only ($\Aut$ table absent):}} \\
$G_2(4)$ & $G_2(4).2$ & full & 75 & ${}^3D_4(3)$ & --- & inner & 741 \\
$G_2(5)$ & $G_2(5)$ & full & 105 & ${}^3D_4(4)$ & --- & inner & 3{,}486 \\
$G_2(7)$ & $G_2(7)$ & full & 190 & $E_6(2)$ & --- & inner & 406 \\
${}^3D_4(2)$ & ${}^3D_4(2).3$ & full & 104 & ${}^2F_4(8)$ & --- & inner & 435 \\
\hline
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Further partial results on $F(T)$ for split $D_4$ and exceptional
families from working notes (for context only; not proved in this manuscript).}
\label{tab:partial}
\small
\begin{tabular}{lp{9.8cm}}
\hline
Ref. & Commuting prime-order pairs $(x,y)$ settled \\
\hline
Prop.\ 33 & $E_6(q),{}^2E_6(q)$ ($\ell=2$), $\mathrm{P}\Omega^+_8(q)$ ($\ell\in\{2,3\}$), $p\neq\ell$: pure graph coset of order $\ell$ $\times$ semisimple $y\in\Inndiag(T)$ of order $r\neq\ell$. \\
Prop.\ 34 & Every Lie type: inner unipotent $\times$ unipotent (via \cite[Theorem~4.6]{GMT12}). \\
Prop.\ 35 & $\mathrm{P}\Omega^+_8(q)$, $p\neq 3$: pure triality $\times$ any order-$3$ partner. \\
Prop.\ 36 & $E_6(q),{}^2E_6(q),\mathrm{P}\Omega^+_8(q)$, $p\in\{2,3\}$: quasi-semisimple order-$p$ graph $\times$ semisimple $y\in\Inndiag(T)$ of order $r\neq p$. \\
Prop.\ 37 & Every exceptional Lie type (any $p$): twisting $\times$ root-element unipotent. \\
Prop.\ 38 & Mixed inner in ${}^2B_2,{}^2G_2,{}^3D_4,{}^2F_4$, and $G_2(q)$ for $p\neq 3$. \\
Prop.\ 39 & $E_6(q)$ ($\ell=2$), $\mathrm{P}\Omega^+_8(q)$ ($\ell\in\{2,3\}$), all $p$: quasi-semisimple graph $\times$ long-root element. \\
Prop.\ 40 & Mixed inner in $F_4,E_6,{}^2E_6,E_7,E_8$ for all odd $q$ and $q=2$ (via \cite{Zie}). \\
Prop.\ 41 & Split exceptional Lie type, char $p$: standard field automorphism of order $p$ $\times$ arbitrary unipotent of order $p$. \\
Prop.\ 42 & Mixed inner in $F_4,E_6,{}^2E_6,E_7,E_8$ for $q=2^f$, $f\ge 3$. \\
\hline
\end{tabular}
\end{table}

\section{Withdrawn claims, open cases, and verification}\label{sec:open}

\begin{remark}[Withdrawn orbit-dimension cutoff]
Earlier working drafts contained Propositions~43--44 claiming an
orbit-dimension cutoff via $|\St(y)|=p^{N-d(y)/2}$ for nontrivial unipotent
$y$. That formula is \emph{false}: $\St$ has $p$-defect zero and vanishes on
every nontrivial $p$-singular element (confirmed in GAP on ${}^3D_4(3)$,
${}^3D_4(4)$, and ${}^2F_4(8)$). The earlier draft also misstated the
smallest nontrivial non-root $D_4$ unipotent class dimension as $14$ instead
of $12$. Corrected Chevie dimensions are: untwisted $D_4$ ($p=0,2,3$):
$0,10,12,12,12,16,18,20,20,20,22,24$; twisted ${}^3D_4$ ($p=0,2,3$):
$0,10,16,18,22,24$; untwisted $F_4$ ($p=2$, below $28$): $16$ ($A_1$),
$16$ ($(\tilde A_1)_2$), $22$ ($\tilde A_1$); twisted ${}^2F_4$:
$0,22,32,34,36,38,40,44,46,48$. Both propositions are withdrawn and unused.
\end{remark}

\subsection*{Remaining open cases for $F(T)$}

\begin{enumerate}
\item \textbf{Split $D_4=\mathrm{P}\Omega^+_8(q)$, $q>2$:} every triality-free
  commuting pair outside the three classes of
  Proposition~\ref{prop:triality} (for example an inner element of order~$3$
  commuting with a nontrivial unipotent element, or semisimple inner-diagonal
  pairs outside the Steinberg range); triality or graph
  automorphisms $\times$ non-long-root unipotent elements; triality in
  char~$3$ $\times$ non-long-root order-$3$ unipotent; non-quasi-semisimple
  graph elements in their own characteristic.
\item \textbf{Mixed inner pairs in exceptional families:} $q=4$ for
  $F_4(4)$, $E_6(4)$, ${}^2E_6(4)$, $E_7(4)$, $E_8(4)$, and $G_2(3^f)$ for
  $f>1$.
\item \textbf{Twisting $\times$ unipotent:} non-root unipotent partners of
  twisting automorphisms of order $r\neq p$, and graph-field automorphisms of
  order $p$ in characteristic $p$.
\item \textbf{Non-twisting graph automorphisms:} non-long-root unipotent
  partners; pure triality of ${}^3D_4(q)$ ($q>2$); non-quasi-semisimple
  graph elements in characteristic $p$ with semisimple partners.
\item \textbf{Non-quasi-semisimple outer $p$-elements} (e.g.\ $\gamma u$ in
  characteristic $2$) and outer pairs outside the above for ${}^2F_4(8)$,
  ${}^3D_4(4)$, ${}^3D_4(3)$, and $E_6(2)$.
\end{enumerate}

\subsection*{External inputs}

External results invoked without re-proof: \cite{GMT12} (alternating groups
$n\ge 5$, linear $\PSL_n(q)$ for $n\ge 3$, unipotent pairs), \cite{DM94}
(Lefschetz evaluation of $|\St|$ on quasi-semisimple elements),
\cite[Proposition~4.9.1]{GLS3} (conjugacy of prime-order twisting elements;
not re-checked separately for ${}^2F_4(2)'$, $G_2(2)'$, ${}^2G_2(3)'$), and
\cite{Zie} (finite-to-algebraic transfer over $\F_3$ for orthogonal linear
pairs and Propositions~40, 42). All GAP scripts and logs are archived under
\texttt{two-leg-reduction/r2/}.

\end{document}